\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\usepackage{enumitem}
\usepackage{pdfpages} 

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\title{\textbf{Using a comb-like sieve method to unify the three major prime distribution conjectures}}
\author{Zoushanzhong \\ Email: zoushanzhong@foxmail.com}
\date{}

\begin{document}

\maketitle

\begin{abstract}
The Twin Prime Conjecture, the Goldbach Conjecture, and the Polignac Conjecture are all conjectures concerning the distribution of prime numbers. This paper introduces a novel sieve-based framework termed the ``Comb Sieve Method''. This approach not only unifies the three conjectures by treating them as different manifestations of an underlying fundamental problem but also circumvents the need to estimate error terms, a common challenge in traditional sieve methods. We believe this framework will open new avenues for research in this area of number theory.
\end{abstract}

\vspace{0.5cm}
\noindent\textbf{MR (2010) Subject classification:} 05A18, 52C10, 51A05, 11A41

\section{Introduction}

We recall that Hilbert presented the Twin Prime Conjecture \cite{ref2} in 1900, which asserts the existence of infinitely many primes \(p\) such that \(p + 2\) is also prime. Despite breakthroughs such as Zhang's \cite{ref4} bounded gaps and Maynard's \cite{ref5} multidimensional refinements, this conjecture remains unproven. Similarly, in the study of the Goldbach Conjecture, although the Chinese mathematician Chen Jingrun achieved the landmark ``1+2'' result (Chen's theorem) \cite{ref7}, the ultimate goal of proving ``1+1'' has yet to be attained.

To address these longstanding challenges, this paper introduces the Comb Sieve Method, which reframes the problems within a geometric framework. By strategically assuming the finiteness of twin primes and the potential falsehood of the Goldbach Conjecture \cite{ref2}, we establish the Comb Sieve Method for these three conjectures. This unified approach rigorously demonstrates that the Goldbach Conjecture, the Twin Prime Conjecture, and the Polignac Conjecture \cite{ref1} belong to the same fundamental class of problems.
\[
\text{Let } P_{N_e} = \{p_1, p_2, \dots, p_m\}, \text{ where } p_m \leq \sqrt{2N_e + 1}, \quad \text{set } T_m = p_1 p_2 \dots p_m = \prod_{i=1}^{m} p_i
\]
If \(N_e = \omega(d)\), then \(N_e\) and \(d\) are called ``Order difference''.

``Order difference'' serves as a crucial basis for our study of the distribution of remaining elements in \(T_m\) and for identifying contradictions. During the analysis of the distribution of the remaining elements in \(T_m\), we observed two instances where ``Order difference'' occurred.

Central to our proof strategy is the derivation of the geometric distribution of residual elements in a prime sieve. This derivation provides a rigorous proof for the conjectures under consideration. Crucially, as our approach avoids any use of probability densities, it eliminates the error terms typically associated with traditional sieve methods. We sincerely invite experts to review and critique this framework and its supporting analysis. We will complete the proof in three steps:
Step 1: Define two ``order differences''.
Step 2: The maximum distance between consecutive elements in sieved.
Step 3: Taking the Twin Prime Conjecture as an example, we will analyze the distribution of the remaining elements in \(T_m\).

\section{Definitions and Preliminaries}

\subsection{Prime and Composite Elements}
Let \(N\) denote the natural numbers and \(Q_{odd} = \{q \mid q \equiv 1 \pmod 2\}\) the odd integers. For \(q \in Q_{odd}\), there exists a unique \(n \in N\) such that \(q = 2n + 1\), \(n \geq 1\). Partition \(Q_{odd}\) into:
\begin{itemize}
    \item Prime Set \(P\): \(P = \{p_i = 2s_i + 1 \mid s_i \in N, p_i \text{ is prime}\}\).
    \item Composite Set \(A\): \(A = \{a_i = 2h_i + 1 \mid h_i \in N, a_i \text{ is composite}\}\).
\end{itemize}
\[
\because P \cup A = \mathbb{N}, \; P \cap A = \varnothing, \quad \therefore s_i \cup h_i = n, \; s_i \cap h_i = \varnothing.
\]

\begin{definition}[\(s\)-Elements and \(h\)-Elements]
For \(p_i \in P\), define \(s_i\) as the prime element where \(p_i = 2s_i + 1\). \(s_i\) is an \(s\)-Element. For \(a_i = p q \in A\), define \(h_i\) as the composite element where \(a_i = 2h_i + 1\). \(h_i\) is an \(h\)-Element.
\end{definition}

\begin{lemma}[Representation of Composite Elements]
Every composite \(h_i\) can be expressed as \(h_i = p_i n + s_i\) for some \(p_i \in P\), \(n \geq 1\).
\end{lemma}
\begin{proof}
Let \(a_i = p q = (2s_i + 1)(2n + 1) = 2(p_i n + s_i) + 1\), hence \(h_i = p_i n + s_i\) and \(n \geq 1\).
\end{proof}

\section{The Comb Sieve Method}

\subsection{Sieving Process}
The goal of this section is to demonstrate how to systematically exclude composite numbers and identify potential twin prime positions by constructing a screening model based on prime number ``combs''.

\begin{definition}[Comb Sieve]
For all \(p_i\), and \(s_i\) one of its comb teeth, add another comb tooth \(n_i\), \(0 \leq n_i < p_i\), as shown in Fig. 1.
\end{definition}

\subsection{Twin Prime Comb Sieve Method}
For a sieve bound \(N_e\), let \(P_{N_e} = \{p_1, p_2, \dots, p_m\}\), where \(p_m \leq \sqrt{2N_e + 1}\). Each prime \(p_i\) acts as a ``comb'' removing residues and \(n_i \equiv s_i + 1 \pmod{p_i}\). The shape of such combs can be shown as Fig. 2.

\begin{lemma}
Suppose that the twin prime is not infinite. If \(s_Z, s_{Z+1} = s_Z + 1\) are the last \(s\)-twins, then for any \(N_e > p_{Z+1}^2 / 2\) satisfying \(\max(p_{N_e}) > p_{Z+1}\) (\(p_{Z+1} = 2(s_Z + 1) + 1\)), take out all the numbers within \(0 \sim N_e\) satisfying \(p_i n + s_i\) and \(p_i n + s_i + 1\), \(p_i \in P_{N_e}\), \(n = 0, 1, 2, 3 \dots\); there is no remainder.
\end{lemma}
\begin{proof}
If there are remaining elements in \(0 \sim N_e\), set it to \(n_e\), then \(n_e \neq p_i n + s_i\) and \(n_e \neq p_i n + s_i + 1\). Because \(n_e \neq p_i n + s_i\), then \(n_e - 1 \neq p_i n + s_i\). Therefore, \(n_e\) and \(n_e - 1\) form an \(s\)-twin, which contradicts the assumption of the lemma. Hence there is no element left within \(0 \sim N_e\).
\end{proof}

\subsection{Polignac Conjecture Comb Sieve Method}
Let \(p\) be a prime number such that \(p + 2t\), \(t > 1\), is also prime. We refer to such pairs \((p, p+2t)\) as \(2t\)-prime pairs. The Polignac Conjecture asks: Do infinitely many prime pairs with fixed even difference \(2t\) exist?

\textit{Proof by Contradiction:}
Assume only finitely many such prime pairs exist. Let \(s_z, s_z + t\) be the last pair of prime elements corresponding to primes \(p_z = 2s_z + 1\) and \(p_z + 2t = 2s_z + 2t + 1 = 2(s_z + t) + 1\). For any sieve bound \(N_e > (p_z^2 + 1) / 2\), after removing all elements satisfying the conditions, the interval \([0, N_e]\) should contain no residual elements. The shape of such combs can be shown as Fig. 3.

If \(\nexists p_z + 2t \in P'\), so after \(N_e\) is filtered by \(p_i n + s_i\), \(p_i n + n_i\) (\(p_i n + n_i\) corresponds to \(p_z + 2t \in P\)), the interval \([0, N_e]\) should contain no residual elements.
\begin{proof}
(Same as the proof method of Twin Prime Comb Sieve Method)
\end{proof}

\subsection{Goldbach Conjecture Comb Sieve Method}
Goldbach Conjecture: \(\forall 2n, n \geq 3\), \(\exists 2n = p_i + p_j\), that is \(n - 1 = s_i + s_j \Longrightarrow N_e = s_u + s_v \Longrightarrow 2N_e + 2 = p_u + p_v\).
Let \(P_{N_e} = \{p_1, p_2, \dots, p_m\}\), where \(p_m \leq \sqrt{2N_e + 1}\). Two opposite directions number axis: \(0 \sim N_e\), \(0 \sim N_e'\) as shown in Fig. 4.

\(s_u = 0 \sim A \neq p_i n + s_i\), \(s_v = B \sim 0 \neq p_j n + s_j\), then A and B correspond to \(N_e = s_u + s_v\). Let \(N_e' \sim B = p_i n + n_i\), \(0 \leq n_i < p_i\). The shape of such combs can be shown as Fig. 5.

If \(N_e \neq s_u + s_v\), so after \(N_e\) is filtered by \(p_i n + s_i\), \(p_i n + n_i\), the interval \([0, N_e]\) should contain no residual elements.
\begin{proof}
(Same as the proof method of Twin Prime Comb Sieve Method)
\end{proof}

The Goldbach Conjecture, Twin Prime Conjecture, and Polignac Conjecture all have a common point: that is, given \(N_e\), there is a set \(P_{N_e} = \{p_1, p_2, \dots, p_m\}\), where \(p_m \leq \sqrt{2N_e+1}\), and each \(p_i \in P_{N_e}\) has two comb teeth. After screening \(N_e\) with \(P_i\), it is determined whether there are any remaining elements in \(N_e\). The difference is that the position of one comb tooth is different.

\section{Order difference}

If \(N_e = \omega(d)\), then \(N_e\) and \(d\) are called ``Order difference''. Let \(T_m = p_1 p_2 \dots p_m = \prod_{i=1}^m p_i\), \(p_i \in P_{N_e}\). If \(p_m > \sqrt{2N_e+1}\), then \(P_{N_e}\) will exhibit a step 1 and step 2 ``order difference'' when screening \(T_m\).

\(\forall N_e \ge p_m^2/2\), set \(P_{N_e} = \{p_1, p_2, \dots, p_m\}\), \(p_{m+1}^2/2 > N_e\), \(P_{N_e}\) is the set of all odd prime numbers less than \(p_m\). After using \(P_{N_e}\) to filter out the elements in \(T_m\) that satisfy \(p_i n + s_i\), \(p_i n + n_i\), according to the Chinese Remainder Theorem, the number of remaining elements in \(T_m\) is \(\prod_{i=1}^m (p_i - 2)\). We obtain the average distance between the remaining elements \(d\) in Lemma \ref{lem:3}.

\begin{lemma}\label{lem:3}
\(d = \prod_{i=1}^m \frac{p_i}{p_i - 2} = \frac{p_1}{p_1 - 2} \frac{p_2}{p_2 - 2} \dots \frac{p_{m-1}}{p_{m-1} - 2} \frac{p_m}{p_m - 2} < p_m\).
\end{lemma}
\begin{proof}
\[
\frac{p_1}{p_1 - 2} \frac{p_2 \dots p_{m-1}}{p_2 - 2 \dots p_{m-1} - 2} \frac{p_m}{p_m - 2} = p_m \left( \frac{p_1 p_2 \dots p_{m-1}}{|p_1 - 2| |p_1 - 2| \dots |p_{m-1} - 2| |p_m - 2|} \right) = p_m A
\]
\[
\therefore p_1 - 2 = 3 - 2 = 1, \quad \therefore A = \frac{p_1}{p_2 - 2} \frac{p_2}{p_3 - 2} \dots \frac{p_{m-1}}{p_m - 2}
\]
\[
p_i - 2 \ge p_{i-1} \quad \text{e.g. } p_i = 11, p_{i-1} = 7 \Rightarrow p_i - 2 = 11 - 2 = 9 > 7.
\]
Thus: \(\frac{p_{i-1}}{p_i - 2} \le 1 = \frac{p_1}{p_2 - 2} \frac{p_2}{p_3 - 2} \dots \frac{p_{m-1}}{p_m - 2} < 1\). \(\therefore A < 1, p_m A < p_m\). \(\therefore d < p_m\).
If \(N_e > p_{m+1}^2/2\), then \(d \ll N_e > p_{m+1}^2/2\), \(\therefore N_e = \omega(d)\) produced its step 1 ``Order difference''.
\end{proof}

\begin{lemma}
When \(d = p_m\), it produced its Step 2 ``Order difference''.
\end{lemma}
\begin{proof}
Let \(\prod_{i=1}^{m} \frac{p_i}{p_i - 2} = \frac{p_1}{p_1 - 2} \frac{p_2}{p_2 - 2} \dots \frac{p_{m-1}}{p_{m-1} - 2} \frac{p_m}{p_m - 2} = p_m\) when all \(\frac{p_{i-1}}{p_i - 2} = 1\) hold. Thus: when \(p_i - p_{i-1} > 2\), if \(p_i - p_{i-1} = 2t, t > 1\), then in \(p_i\), add \(2t - 2\) screening elements to make \(p_i - p_{i-1} = 2\), \(\prod_{i=1}^{m} \frac{p_i}{p_i - \gamma_i} = \frac{p_1}{p_1 - \gamma_1} \dots \frac{p_{i-1}}{p_{i-1} - \gamma_i} \dots \frac{p_m}{p_m - \gamma_m} = p_m\), \(\gamma_i = 2t - 2\), \(\exists! p_i - p_{i-1} = 2, t = 2\).

Let \(P_{N_e} = \{p_1, p_2, \dots, p_m\}\) be primes \(< N_e\). We define:
Twin primes \(A = \{p_i - p_{i-1} = 2\}\)
Non-twin primes \(B = \{p_i - p_{i-1} > 2\}\)
By the Twin Prime Ratio Theorem, \(|A|/|B| \to 0\) as \(p_m \to \infty\) \cite{ref3}. This means that \(p_i\) in \(B\) can increase \(p_i + n_i\), \(n_i = p_i - p_{i-1} \ge 2\). When \(d < p_m\), \(p_i + n_i\), the total number of \(M\) is: \(M = \sum_{i=1}^m 2 = 2m\). Let \(p_i\) in \(B\) can increase \(\sigma\). \(\therefore |A|/|B| \to 0\), \(\therefore \sigma \gg M = 2m, \sigma = \omega(2m)\).
\end{proof}

\(\sigma = \omega(2m)\) indicates that if \(P_{N_e}\) is used to sieve \(T_m\), then to maintain the average distance \(d = p_m\) among the remaining elements in \(T_m\), it is necessary to add infinitely more comb teeth to the set \{Non-twin primes\} of primes than the \(2m\) comb teeth. Thus if \(d = p_m\), the second ``order difference'' has occurred. \(d\) is the average distance of the distribution of remaining elements and is an important parameter for future discussions on the distribution of remaining. \(N_e = \omega(d)\) and \(\sigma = \omega(2m)\) are important bases for generating full-text analysis proofs, which are precise mathematical proofs and unrelated to density probability and statistics.

\subsection*{A Heuristic Overview of the Distance Distribution (Non-essential Reading)}
After \(P_{N_e}\) screening \(T_m\), the distribution of remaining elements in each \(T_m / p_i\) cycle is basically uniform.

\textit{Note on the role of this section.} The purpose of this section is solely to help the reader develop an intuitive picture of the distribution of remaining elements after sieving. It is not a lemma, not a proposition, and not a logical premise for the proof in Section 6. The formal proof that follows does not depend on any of the observations made here. Readers who wish to proceed directly to the proof may skip this section without loss of rigor.

\textit{Proof:}
\(T_m = \prod_{i=1}^m p_i, P_{N_e} = \{p_1, p_2, \dots, p_m\}\), where \(p_i\) are primes and \(m\) is sufficiently large. After sieving out two elements from \(T_m\), according to the Chinese Remainder Theorem, the remaining set \(G\) has size: \(g_T = \prod_{i=1}^m (p_i - 2)\).

Goal: Prove that the elements of \(g_T\) are uniformly distributed in each \(T_m / p_i\) period within the range of \(T_m\).

Inference: Because the Twin Prime Comb Sieve Method from \(0\) to \(T_m - 1\) is the same as from \(T_m - 1\) to \(0\) (using the same \(P_{N_e}\) criterion), \(g_T\) is symmetrically distributed about the midpoint \((T_m - 1)/2\) within \(T_m\). (Similarly, the Goldbach Conjecture Comb Sieve Method and Polignac Conjecture Comb Sieve Method can also find symmetry points in \(T_m\)).

Let \(P_{N_e} = \{p_1, p_2, \dots, p_m\}\) be the set of the first \(m\) primes. Let \(A \subseteq \binom{P_{N_e}}{k}\) be a subset of \(k\) primes. Then there exists: \(\frac{T_m}{A} = T_{m-t}\), \(1 \leq t < k\). For \(t = 1\), take \(A = \{p_i\}\), then \(T_{m-1} = T_m / p_i\).

Consider two distinct primes \(p_i\) and \(p_{i+n}\), and their corresponding quotients: \(T_m / p_i\) and \(T_m / p_{i+n}\). Since \(T_m\) is a product of primes, its structure is periodic. In the residue classes modulo \(p_i\) or \(p_{i+n}\), each class appears uniformly. Therefore, after sieving out one prime, the remaining elements are uniformly distributed in \(T_m\). Due to the symmetry and periodicity of the residue classes, the distributions of remaining elements in the quotient structures corresponding to different primes are essentially the same.

For example: consider the structure modulo \(T_m/3\). In a segment \(T_m\), there are three periods of length \(T_m/3\). The distribution of remaining elements within each such period is approximately uniform. Similarly, for a general prime \(T_m/p_i\), there exist analogous \(T_m/p_i\) periods, and the distribution within each period is also nearly uniform.

If we add the inference that the \((T_m/p_i - 1)/2\)-symmetry points of each \(T_m/p_i\) period are added, then the uniform distribution of \(g_T\) in \(T_m\) becomes even more apparent. Because these various \(T_m/p_i\) periods are interwoven throughout \(T_m\), the remaining elements in \(T_m\) as a whole do not exhibit extreme clustering or significant deviation from a uniform distribution.

For example: \(N_e = \omega(d)\), if \(d \ge N_e\), exhibit extreme clustering or significant deviation from a uniform distribution. In Section 5, we will prove that this distribution is impossible. For \(t > 1\): expanding to the case of filtering multiple prime numbers, \(T_m\) contains numerous \(T_m/p_{i+n}\) periods that are intertwined with each other. According to the Chinese Remainder Theorem, the distribution of residual elements in each \(T_m/p_{i+n}\) period is basically the same. The Chinese Remainder Theorem ensures the independence and symmetry of the residual class structure of different prime numbers. Therefore, the remaining set \(G\) after screening multiple prime numbers is uniformly distributed in any of the same \(T_m/p_{i+n}\) periods in \(T_m\).

From the above proof, it can be seen that after sieving \(T_m\) with respect to the primes \(p_i\), the distances between the two remaining elements in \(T_m\) are not isolated; they are intertwined with the numerous \(T_{m-i}\) periods in \(T_m\). For example, if a spacing of \(0\) to \(K\) appears in the \(T_m/p_i\) period, then according to the Chinese Remainder Theorem, there are also \(p_i - 2\) instances of the \(K\)-spacing in \(T_m\). According to the inference, we can also find a large number of symmetric points with a distance of \(K\).

The step 1 and step 2 order differences, together with \(A\), will provide us with a powerful toolkit for proving the propositions. Let's demonstrate the practical application of the comb screening method through a specific example: Let \(P_{N_e} = \{p_1, p_2, p_3, p_4\}\), \(p_1 = 3, p_2 = 5, p_3 = 7, p_m = p_4 = 11, T_m = T_4 = p_1 p_2 p_3 p_4 = 1155\).
\[
p_1 p_2 p_3 p_4 = T_4, \quad g_T = (p_1 - 2)(p_2 - 2)(p_3 - 2)(p_4 - 2) = 158.
\]
\(d = \frac{1155}{158} \approx 7.31\). If \(d = 11\), then \(p_4 \to 11 - 2 \to 11 - 4\).
\[
g_T = (p_1 - 2)(p_2 - 2)(p_3 - 2)(p_4 - 4) = 105, \quad d = \frac{1155}{105} = 11 = p_4, \quad N_e = \frac{p_m^2 - 1}{2} = \frac{11^2 - 1}{2} = 60.
\]
When \(d < p_m\), \(d \ll \frac{p_m^2 - 1}{2}\). When \(d = p_m\), \(d \ll \frac{p_m^2 - 1}{2} = N_e\).

Obviously, if \(p_m \to \infty\) and \(|A|/|B| \to 0\), to make \(d = p_m\) we must increase \(\sigma\), and \(\sigma = \omega(2m)\). This means that on the basis of the original \(\{P_{N_e}\}\), we add infinitely many identical \(\{P_{N_e}\}\), and after screening \(T_m\) with the \(\{P_{N_e}\}\), the average distance between the remaining elements is \(d = p_m \ll N_e\). Because after \(P_{N_e}\) screening \(T_m\), the distribution of remaining elements in each \(T_m/p_i\) cycle is basically uniform, it is impossible to generate \(d \geq N_e\). Although the step 2-order difference produces an obvious result, this does not constitute a rigorous mathematical proof. The proof based on step 1-order differences, however, provides insight into the variation patterns of the remaining elements within \(T_m\). Below, we will employ step 1-order differences to prove this proposition in a rigorous mathematical manner.

\section{Prove the infinite existence of twin prime numbers using the concepts of distance and area in geometry}

Because the distribution of \(g_T\) is roughly uniform within a single period of \(T_m/p_i\), so \(d \ge N_e\) is contradictory; this chapter analyzes the distribution of \(g_T\) in \(T_m\) to solve the contradiction. Because there are phenomena of different orders in the distribution of remaining elements, in the proof that follows, we will introduce three major approximations (During the proof process, each error is clearly indicated). The error from these approximations will always be chosen to favor the statement we are proving. As some of the numerical bounds are deliberately loose, the reader need not concern themselves with optimizing this precision.

\begin{lemma}
After using \(P_{N_e}\) to comb \(T_m\), denote the number of remainder elements as \(g_T\). Then when \(m \to \infty\), \(\exists j < m\), satisfying \((p_j^2 - 1)/2 \ge 2T_m/g_T\), and \(m - j \to \infty\).
\end{lemma}
\begin{proof}
\(d = T_m/g_T < p_m\), (error 1: neglected when \(d = p_m\), \(\sigma = \omega(2m)\)).
Let \(p_d\) be the largest prime number less than \(\sqrt{4p_m+1}\), that is \(p_d < \sqrt{4p_m+1}\) and \(p_{d+1} \ge \sqrt{4p_m+1}\). It is well known that the number of prime numbers less than \(p_m\) is \(\pi(p_m) \approx p_m/\log p_m\) \cite{ref1}. The number of prime numbers less than \(p_d\) is \(\pi(p_d) \approx p_d/\log p_d\). Obviously, when \(m \to \infty\), \(\pi(p_m) \gg \pi(p_d)\) \cite{ref2}. Let \(j = d+1\), then \((p_j^2 - 1)/2 \ge 2p_m \ge 2T_m/g_T\) and \(m - j \to \infty\).
\end{proof}

Because after \(P\) screening \(T_m\), the distribution of remaining elements in \(T_m\) is uniform, so we now come to analyze the changes of remainder elements' distributions within \(0 \sim T_m\) when it is combed by elements in set \(\{p_1, p_2, p_3, \dots, p_i, \dots, p_m\}\). When \(0 \sim T_m\) hasn't been combed, element pairs within \(0 \sim T_m\) whose distance equals to 1 form the set:
\(D(d=1) = \{(0,1), (1,2), (2,3), \dots, (T_m-1), T_m\}\). The total number of these pairs is \(T_m\).
Element pairs whose distance equals to 2 form the set:
\(D(d=2) = \{(0,2), (1,3), (2,4), \dots, (T_m-2), T_m\}\). The total number of these pairs is \(T_m-1\).
Element pairs whose distance equals to 3 form the set:
\(D(d=3) = \{(0,3), (1,4), (2,5), \dots, (T_m-3), T_m\}\). The total number of these pairs is \(T_m-2\).
\dots \dots
Element pairs whose distance equals to \(K\) form the set:
\(D(d=K) = \{(0, K), (1, K+1), (2, K+2), \dots, (T_m-K), T_m\}\).

When using comb \(p_1 = 3\) to comb out those points within \(0 \sim T_m\) equal to \(p_1 n + 1\), \(p_1 n + 2\), \(n = 0,1,2,3,\dots\), we obtain that the number of remainder elements within \(0 \sim T_m\) is \(T_m / 3 = p_2 p_3 \dots p_m = \prod_{i=2}^m p_i\), and the distance of any two remainder elements is \(3n\). For example, element pairs with distance 3 form the set:
\(D(d=3) = \{(0, 3), (3, 6), (6, 9), \dots, (T_m-3), T_m\}\), the total number of such pairs is \(T_m/3\).
Element pairs with distance 6 form the set:
\(D(d=6) = \{(0, 6), (3, 9), (6, 12), \dots, (T_m-6), T_m\}\), the total number of such pairs is \((T_m/3) - 1\).
Element pairs with distance \(3n\) form the set:
\(D(d=3n) = \{(0, 3n), (3, 3n+3), (6, 3n+6), \dots, (T_m-3n), T_m\}\), the total number of such pairs is \((T_m/3) - n + 1\).

\begin{definition}[Pure Distance Pairs and Mixed Distance Pairs]
Let the distance between two remaining elements be \(K\), \(\forall D(d=K)\). If there are no other elements in \(d\), we call this segment \(K\)-pure distance pairs, represent the set they form as \(C(d=K)\), and represent the number as \(g(C(d=K))\). \(\forall D(d=K)\), if there are other elements in \(d\), we call them \(K\)-mixture distance pairs. Represent the set they form as \(Z(d=K)\) and the numbers as \(g(Z(d=K))\).
\[
\text{So } g(C(d=K)) + g(Z(d=K)) = g(D(d=K)).
\]
Obviously, \(g(D(d=K)) > g(Z(d=K))\). (error 2: neglected \(g(C(d=K))\)).
\end{definition}

We only discuss the distribution of pure distance pairs here. We know that after \(0 \sim T_m\) is combed by \(p_1\) and \(p_2\), there are only two different pure distance pairs within \(0 \sim T_m\), which respectively form the sets \(C(d=3)\) and \(C(d=6)\); the other distance pairs are all mixed distance pairs. From the fact that all the remainder elements between \(0 \sim p_1 p_2\) are \(0, 6, 9, 15\), we obtain that remainder elements between \(0 \sim T_m\) are \(0, 6, 9, 15, 21, 24, 30 \dots 15n, 15n+6, 15n+9 \dots\) The total number of such elements is \((p_1 - 2)(p_2 - 2)p_3 \dots p_m\). After \(0 \sim T_m\) is combed by \(p_1, p_2, p_3\), the remainder elements between \(0 \sim p_1 p_2 p_3 = 105\) are \(0, 6, 9, 15, 21, 30, 36, 51, 54, 69, 75, 84, 90, 96, 99, 105\).

We can deduce that within \(0 \sim p_1 p_2 p_3 = 105\):
\[
g(C(d=3)) = 3, \quad g(C(d=6)) = 8, \quad g(C(d=9)) = 2, \quad g(C(d=15)) = 2.
\]
And within \(0 \sim T_m\):
\[
g(C(d=3)) = 3 p_4 p_5 \dots p_m, \quad g(C(d=6)) = 8 p_4 p_5 \dots p_m,
\]
\[
g(C(d=9)) = 2 p_4 p_5 \dots p_m, \quad g(C(d=15)) = 2 p_4 p_5 \dots p_m.
\]
From the above discussion, it can be seen that if the maximum pure distance after \(P\) comb selection is \(D\), then there are \(P-2\) \(D\) in \(T_m\). As the comb length \(p_i\) increases, one or both ends of the \(P-2\) \(D\) distances will be combed out, and the maximum pure distance \(D\) will also increase.

The maximum pure distance is represented as follows: the pure distance distribution within the range of \(0 \sim T_m\) is shown in Fig. 6, where the area of the graph is \(T_m\), namely:
\[
3 \times g(C(d=3)) + 6 \times g(C(d=6)) + \dots + mc \times g(C(d=mc)) = T_m,
\]
and the average distance \(d = T_m / g_T\).

Fig. 6 shows the distribution of pure distance pairs within \(0 \sim T_m\) after combed by \(p_1, p_2, \dots, p_K\). We analyze after \(0 \sim T_m\) is combed by \(p_i\), the relation between \(C(d=K)\) and \(D(d=K)\).

\begin{lemma}
\(\forall C(d=k_a), \exists g(C(d=k_a))\), settle for \(g(C(d=k_a)) \leq g(D(d=k_a))\).
\[
g(D(d=k_a)) = (p_1 - \gamma_1)(p_2 - \gamma_2) \dots (p_i - \gamma_i)(p_{i+1} - 4) \dots (p_m - 4)
\]
\[
= \prod_{i=1}^e (p_i - \gamma_i) \prod_{i=e+1}^m (p_i - 4) \quad (p_{e+1} > k_a + 1).
\]
When \(p_i \leq k_a + 1\), \(2 \leq \gamma_i \leq 4\). When \(p_i > k_a + 1\), \(\gamma = 4\).
\end{lemma}

\textit{Note:} The proof in Chapter 7 relies only on the result \(\gamma = 4\) from Lemma 7, ignoring \(\gamma = 2\) and \(\gamma = 3\). Consequently, the purpose of Lemma 7 is merely to assert the existence of \(\gamma = 2\) and \(\gamma = 3\), for completeness, a step that is logically incidental to the main proof's rigor. Thus, readers can omit reading through its proof steps.

\begin{proof}
Assume that \((a, a+k)\) is a \(k\)-distance pair within \(0 \sim p_1 p_2 p_3 \dots p_i\). After \(0 \sim T_m\) is combed by \(p_1, p_2, p_3, \dots, p_i\), since \(k\)-distance pairs appear periodically with period \(p_1 p_2 p_3 \dots p_i\) within \(0 \sim T_m\), set \(E = \{(n p_1 p_2 p_3 \dots p_i + a, n p_1 p_2 p_3 \dots p_i + a + k) \mid n = 0, 1, 2, \dots\}\). Because \(p_1 p_2 p_3 \dots p_i + a \equiv a \pmod{p_{i+1}}\), and \(p_1 p_2 p_3 \dots p_i + a + k \equiv (a + k) \pmod{p_{i+1}}\), \(\therefore 2 \leq \gamma_i \leq 4\). We come to discuss the bound of \(\gamma\), we just discuss the maximal and minimal value of \(\gamma\).

(A) When \(k = n p_{i+1}\), within \(n_s p_1 p_2 p_3 \dots p_i + a\) and \(n_s p_1 p_2 p_3 \dots p_i + a + k\), \(\because k = n p_{i+1}\), \(\therefore a, a+k\) is combed out by comb \(p_{i+1}\)'s same tooth, then \(\gamma = 2\).

(B) When \(k = n p_{i+1} \pm 1\), assume \(k = n p_{i+1} + 1\). If \(n_i p_1 p_2 p_3 \dots p_i + a\) is combed out by comb \(p_{i+1}\)'s \(s_i\) tooth, \(\because k = n p_{i+1} + 1\), \(\therefore n_i p_1 p_2 p_3 \dots p_i + a + k\) is combed out by comb \(p_{i+1}\)'s \(s_i + 1\) tooth, and that \(n_i p_1 p_2 p_3 \dots p_i + a\) just is combed out by comb \(p_{i+1}\)'s \(s_i + 1\) tooth, then \(n_i p_1 p_2 p_3 \dots p_i + a + k\) is not combed out by comb \(p_{i+1}\)'s tooth. Here \(\gamma = 3\). In the same way, when \(k = n p_{i+1} - 1, \gamma = 3\).

(C) When \(k \neq n p_{i+1}, k \neq n p_{i+1} \pm 1\) or \(n p_{i+1} > k + 1\), since \(n_u p_1 p_2 p_3 \dots p_i + a\) and \(n_u p_1 p_2 p_3 \dots p_i + a + k\) is not at one time combed out by comb \(p_{i+1}\)'s tooth, here \(\gamma = 4\). Inductively, the equation is proved.
\end{proof}

\section{An Unending Existence Proof of Prime Twins}

If prime twins don't exist endlessly, assume that \(p_Z, p_{Z+1} = p_Z + 2\) are the last prime twins, then \(s_Z = (p_Z - 1)/2, s_{Z+1} = s_Z + 1 = ((p_Z + 2) - 1)/2\) are the last \(s\)-twins. Let \(p_u > p_{Z+1}\), comb with set \(\{p_1 p_2 p_3 \dots p_Z p_{Z+1} p_{Z+2} \dots p_u\}\) is combed, \(0 \sim (p_u^2 - 1)/2\) there is no remainder. Set \(\{p_1, p_2, p_3 \dots p_u, p_{u+1}, p_{u+2} \dots p_v\}\), set \((p_u^2 - 1)/2 \ge 2T_v / g_{T_v}\) (\(p_u\) and \(p_v\) are a pair of dependent variables), \(T_v = p_1 p_2 p_3 \dots p_u p_{u+1} p_{u+2} \dots p_v\), \(g_{T_v}\) is the number of remaining elements after comb selects \(T_v\).
\[
g_{T_v} = (p_1 - 2)(p_2 - 2)(p_3 - 2) \dots (p_v - 2) = \prod_{i=1}^v (p_i - 2)
\]
\[
\because (p_u^2 - 1)/2 \ge 2T_v / g_{T_v}, \quad (Z+1 < u < v), \quad \therefore (v-u)/u = n, \; v \gg u.
\]

Divide the set \(\{p_1, p_2, \dots, p_u, p_{u+1}, \dots, p_v\}\) into \(\{p_1, p_2, \dots, p_u\}\) and \(\{p_{u+1}, p_{u+2}, \dots, p_v\}\) two parts.
First, comb \(T_v\) with \(p_1, p_2, \dots, p_u\), in \(T_v\), different pure distance pairs \(g(C(d=k_i))\), \(k_i=3, 6, \dots, l\) (\(l\) is max pure distance), \(l > (p_u^2 - 1)/2 \ge 2T_v / g_{T_v}\). The pure distance distribution in \(0 \sim T_v\) is shown in Fig. 7, and its area is \(T_v\).

Next, comb \(T_v\) with \(p_{u+1}, p_{u+2}, \dots, p_v\). In this case, the number of different pure distances is \(g'(C(d=k_i))\), \(k_i=3, 6, \dots, l, \dots, m\). \(l \sim m\) is the number of new pure distances selected by \(\{p_{u+1}, p_{u+2}, \dots, p_v\}\) comb. The pure distance distribution in \(0 \sim T_v\) is shown in Fig. 8, and its area is \(T_v\).

In Fig. 8, values with pure distance greater than \(l\) are all generated by selecting \(0 \sim T_v\) by \(p_{u+1}, p_{u+2} \dots p_v\) comb. Compare the area distribution of Fig. 7 and Fig. 8, the change of area formed by pure distance less than \(l\), that is \(\frac{g(C(d=k_i))}{g'(C(d=k_i))} = n\), (\(k_i=3, 6, 9 \dots l\)), then \(n\) increases with the increase of \(u, v\).

\textit{Proof:}
Let \(M_c = g(C(d=k_c))\), \(M_c\) is the pure distance quantity after \(0 \sim T_v\) is combed by \(p_1, p_2, p_3 \dots p_u\). Set \(g'(C(d=k_c)) = M_c \prod_{i=u+1}^v p_i\), \(3 \leq k_i \leq l\). If \(g'(C(d=k_i))\) is the pure distance quantity after \(0 \sim T_v\) is combed by \(p_1, p_2, p_3 \dots p_u \dots p_v\), then
\[
g'(C(d=k_a)) \leq \prod_{i=1}^e (p_i - \gamma_i) \prod_{i=e+1}^v (p_i - 4). \text{ We have:}
\]
\[
\frac{g(C(d=k_i))}{g'(C(d=k_i))} = \frac{M_c \prod_{i=u+1}^v p_i}{g'(C(d=k_a))} \geq \frac{M_c \prod_{i=u+1}^v p_i}{\prod_{i=1}^e (p_i - \gamma_i) \prod_{i=e+1}^v (p_i - 4)}
\]
\[
= \frac{M_c}{\prod_{i=1}^e (p_i - \gamma_i)} \frac{\prod_{i=u+1}^v p_i}{\prod_{i=e+1}^v (p_i - 4)}
\]
Because \(v \gg e\), so in the above equation, we only need to analyze \(\frac{\prod_{i=u+1}^v p_i}{\prod_{i=e+1}^v (p_i - 4)}\). \(\because \frac{p_i}{p_i - 4} > 1\), \(\therefore \frac{\prod_{i=u+1}^v p_i}{\prod_{i=e+1}^v (p_i - 4)} \to \infty\) as \(v \to \infty\) (error 3: neglected \((p_i - 3)\) and \((p_i - 2)\)). \(\because \frac{v-u}{u} = n, v \to \infty, n \to \infty\), \(\therefore \frac{M_c}{\prod_{i=1}^e (p_i - \gamma_i)} \frac{\prod_{i=u+1}^v p_i}{\prod_{i=e+1}^v (p_i - 4)} = n\). \(n\) increases with the increase of \(u, v\).

Fig. 9 is pure distance distribution after \(0 \sim T_v\) is combed by \(p_1, p_2, p_3 \dots p_u \dots p_v\).
In Fig. 9, \(S_1\) is an area map made up of pure distance \(g'(C(d \le l))\):
\[
S_1 = 3 \times g'(C(d=3)) + 6 \times g'(C(d=6)) + \dots + l \times g'(C(d=l)).
\]
\(S_2\) is an area map made up of pure distance \(g'(C(d > l))\):
\[
S_2 = (l+3)g'(C(d=l+3)) + (l+6)g'(C(d=l+6)) + \dots + (mc)g'(C(d=mc)).
\]
We can get \(\frac{S_2}{S_1} \to \infty\) as \(v \to \infty\), that is \(S_2 \gg S_1\).
In Fig. 9, Point \(k_l\) corresponds to \(d=l\), \(\therefore l \ge 2T_v/g_{T_v}\). \(\therefore\) the distance from 0 to point \(k_l\) must be greater than \(g_{T_v}/2\). If \(k_l < \frac{g_{T_v}}{2}\), then \(l \frac{2T_v}{g_{T_v}} > T_v\).
Set \(g_{T_v}/t\) it's a point in the \(S_1\) area, \(t>2\), the pure distance corresponding to point \(g_{T_v}/t\) is \(k_v\). Set \(k_v = \frac{T_v}{g_{T_v}} \beta\), \(0 < \beta < 1\). If the average number of remaining elements in \(g(C(d=3)) \sim g(C(d=k_v))\) is \(g_v\), then
\[
g_v \frac{k_v}{3} = \sum_{i=3t}^{k_v} g(C(d=i)) \quad \text{that is} \quad k_v = \frac{3}{g_v} \sum_{i=3t}^{k_v} g(C(d=i)),
\]
\(\therefore k_v = \frac{T_v}{g_{T_v}} \beta\), \(\therefore \frac{3}{g_v} \sum_{i=3t}^{k_v} g(C(d=i)) = \frac{T_v}{g_{T_v}} \beta\) have:
\[
\beta = \frac{3 g_{T_v}}{T_v g_v} \sum_{i=3t}^{k_v} g(C(d=i)).
\]
Comparison between the previous equation and the above, we have
\[
\frac{M_c}{\prod_{i=1}^e (p_i - \gamma_i)} \frac{\prod_{i=u+1}^v p_i}{\prod_{i=e+1}^v (p_i - 4)}, \quad \frac{S_2}{S_1} \to \infty \text{ as } v \to \infty.
\]
Because the previous equation tends to infinity as \(v \to \infty\), so the above equation must tend to \(0\) as \(v \to \infty\).

\textit{Proof:}
\(k_v = \frac{T_v}{g_{T_v}}\). If \(\beta\) is not convergent and tends to be zero, then \(k_v \to \epsilon\) as \(v \to \infty\). \(g_{T_v}/t \sim \frac{g_{T_v}}{2}\) range is in the \(S_1\) region, and \(S_\epsilon > \left(\frac{g_{T_v}}{2} - \frac{g_{T_v}}{t}\right) k_v = \left(\frac{g_{T_v}}{2} - \frac{g_{T_v}}{t}\right) \epsilon\). \(S_\epsilon\) increases with the increase of \(v\), making \(\frac{S_2}{S_1} \to \infty\) not tenable as \(v \to \infty\), so the equation must tend to \(0\) as \(v \to \infty\).

In the equation, although there is \(\frac{g_{T_v}}{T_v} \to 0\) as \(v \to \infty\), \(\sum_{i=3t}^{k_v} g(C(d=i)) > g_v\) is divergent, it is an \(\infty \times 0\) series, with no definite trend. That is:
\[
\frac{1}{g_v}\sum_{i=3t}^{k_v}g(C(d=i)) = \frac{k_v - 3}{3} g_v.
\]
Obviously, \(\frac{k_v - 3}{3} g_v\) increases with the increase of \(v\). In the equation, although there is \(\frac{g_{T_v}}{T_v} = \frac{(p_1 - 2)(p_2 - 2) \dots (p_v - 2)}{p_1 p_2 p_3 \dots p_v} \to 0\) as \(v \to \infty\), but \(\frac{p_v - 2}{p_v} \to 1\) as \(v \to \infty\), so the convergence rate is slower than the divergence rate of \(\frac{k_v - 3}{3} g_v\). So the equation will not converge to 0, so the original assumption is not true, so the twin prime number is infinite.

The proposition has been proven!

\section{The prospect of using step 2 ``step difference'' to solve such problems}

This section only provides a rough overview of Lemma 4, without delving into in-depth proofs. Only as a prospect introduction for using ``Comb Sieve Method'' to solve problems related to prime number distribution.
In Lemma 3:
\[
d = \prod_{i=1}^m \frac{p_i}{p_i - 2} = \frac{p_1}{p_1 - 2} \frac{p_2}{p_2 - 2} \dots \frac{p_{m-1}}{p_{m-1} - 2} \frac{p_m}{p_m - 2} < p_m.
\]
Let \(\prod_{i=1}^m \frac{p_i}{p_i - 2} = \frac{p_1}{p_1 - 2} \frac{p_2}{p_2 - 2} \dots \frac{p_{m-1}}{p_{m-1} - 2} \frac{p_m}{p_m - 2} = p_m\), when all \(\frac{p_{i-1}}{p_i - 2} = 1\) hold (Lemma 4).
In Lemma 4, \(|A|/|B| \to 0\) indicating sparse twin prime numbers, means that \(d\) equals \(p_m\) only when the number of teeth added to the non-twin prime set is infinitely many times greater than the original number of teeth (compared to a quantity of \(2M\) comb teeth).
Lemma 5: After \(P\) screening \(T\), the distribution of remaining elements in \(T\) is uniform. If \(d \geq p_{m/2}^2\), the twin prime density will be abnormally high. This is contradictory to \(|A|/|B| \to 0\).
There is also key evidence:
If twin prime numbers are finite, in \(T_m\), \(T_{\text{Twin primes}} = \prod_{i=1}^z p_i p_{i-1} = C\), \(p_i - p_{i-1} = 2\) is constant. If \(T_{\text{Twin primes}}\) is a constant, an infinite increase in \(i\) will lead to a series of irreconcilable contradictions in subsequent transformations. We will use mathematical logic to prove the irreconcilability of these contradictions. However, since the first step of the proof of order in this article has already produced results consistent with the twin prime conjecture, the second step of the proof of order is mainly to prepare for conjectures related to such problems, such as the Mason conjecture. This article will not delve into this aspect in depth for now.
Since the step 1 ``step difference'' has already been used to prove the twin prime conjecture, it can likewise be employed to prove the Polignac conjecture and the Goldbach conjecture. By combining the first and second step differences, proving conjectures such as the twin prime conjecture becomes straightforward. The author is currently applying this method to address the Mason conjecture. Should this paper be accepted by a journal, the author will subsequently submit a paper demonstrating the infinitude of Mason primes.

\vspace{1cm}
\noindent\textbf{Declaration:}
\begin{enumerate}
    \item The authors declare that there are no conflicts of interest regarding the publication of this paper.
    \item All references cited in this paper are from publicly available online sources.
\end{enumerate}

\includepdf[pages=-]{fig.pdf}

\end{document}